\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Splitting the real line into three everywhere isomorphic pieces},pdfauthor={August Norman}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\title{Splitting the real line into three everywhere isomorphic pieces}
\author{August Norman}\date{2 January 2027}
\begin{document}\maketitle\emergencystretch=3em
\begin{abstract}
We show that the real line can be partitioned into three sets $A,B,C$ such that $A\cap I$, $B\cap I$ and $C\cap I$ are order-isomorphic for every open interval $I$. This answers a question of Ervin, who proved that no such partition into two sets exists and conjectured that one into three sets does. The same holds for every finite number of sets from three on. The proof was generated by an AI model and has been checked in the Lean proof assistant.
\end{abstract}

\section{Introduction}
Call disjoint sets of reals \emph{everywhere isomorphic} if, for every open interval $I$, bounded or not, their intersections with $I$ are isomorphic as linear orders. Ervin \cite{Ervin} proved that $\R$ is not the union of two disjoint everywhere isomorphic sets, although $\R\setminus\Q$ is. The paper asks:
\begin{quote}
\textbf{Question \cite{Ervin}.} Does there exist a partition $\R=A\cup B\cup C$ such that for every open interval $I$ we have $A\cap I\cong B\cap I\cong C\cap I$?
\end{quote}
Ervin showed that the isomorphisms $A\cap I\to B\cap I$ and $B\cap I\to C\cap I$ cannot both come from one automorphism of $I$ for every $I$, and conjectured that a partition with two different automorphisms exists. More generally, the paper leaves open whether $\R$ can be partitioned into $n$ everywhere isomorphic sets for some $n>2$.

\begin{theorem}\label{main}
For every integer $n\ge3$ there is a partition of\/ $\R$ into $n$ everywhere isomorphic sets.
\end{theorem}

We know of no earlier proof. The theorem also holds for a countably infinite number of sets (Remark \ref{countable}).

\medskip\noindent\textbf{Idea of the proof.} Think of the partition as a colouring of $\R$. We choose countably many increasing homeomorphisms $g$ in advance, and ask that each of them carry one given colour class onto another on some interval. Every such request is a condition linking the colours of $x$ and $g(x)$. For a generic choice of the homeomorphisms, finitely many points are never linked by more conditions than there are points. By Hall's theorem each condition can then be assigned to one of its two points, with no point used twice. Such a system can be solved with three colours, but in general not with two.

\section{Setup}\label{setup}
Fix a set $K$ of $n\ge3$ colours, say $K=\{0,\dots,n-1\}$. The sets $D_Z=\Q+Z\sqrt2$, for $Z\in K$, are disjoint, countable and dense in $\R$. Let $D$ be their union.

For each pair $X,Y\in K$ choose a colour $Z(X,Y)$ different from $X$ and from $Y$. A \emph{label} is a quadruple $k=(X,Y,c,c')$ with $X,Y\in K$, with $c<c'$, and with $c,c'\in D_{Z(X,Y)}$. There are countably many labels. We write $X_k,Y_k,c_k,c'_k$ for the entries of $k$.

For each label $k$ let $u_k\colon\R\to\R$ be a function with
\begin{equation}\label{disp}
|u_k(x)-u_k(y)|\le\tfrac12|x-y|\quad\text{for all }x,y,\qquad u_k(x)=0\quad\text{for }x\notin(c_k,c'_k),
\end{equation}
and put $g_k(x)=x+u_k(x)$. Then $g_k$ is a strictly increasing homeomorphism of $\R$ that fixes $c_k$ and $c'_k$, so it maps $(c_k,c_k')$ onto itself. An \emph{edge} is a pair $e=(k,x)$ with $x\in(c_k,c'_k)$. Its \emph{ends} are $x$ and $g_k(x)$, which may coincide.

\begin{lemma}\label{enough}
Suppose that $f\colon\R\to K$ satisfies
\begin{enumerate}
\item[\textup{(a)}] $f(d)=Z$ for every $Z\in K$ and $d\in D_Z$;
\item[\textup{(b)}] $f(x)=X_k$ if and only if $f(g_k(x))=Y_k$, for every edge $(k,x)$.
\end{enumerate}
Then the sets $f^{-1}(X)$, $X\in K$, are everywhere isomorphic.
\end{lemma}
\begin{proof}
Let $I$ be a nonempty open interval, let $X,Y\in K$, and let $Z=Z(X,Y)$. Since $D_Z$ is dense, there are points $z_m\in D_Z\cap I$, $m\in\Z$, with $z_m<z_{m+1}$ for all $m$, that converge to the two ends of $I$ as $m\to\pm\infty$. Let $g\colon I\to I$ agree with $g_k$ on $[z_m,z_{m+1}]$, where $k=(X,Y,z_m,z_{m+1})$. This is well defined, and $g$ is an increasing bijection of $I$. By (a) the points $z_m$ have colour $Z$, so they lie neither in $f^{-1}(X)$ nor in $f^{-1}(Y)$. By (b), any other point $x\in I$ has colour $X$ if and only if $g(x)$ has colour $Y$. So $g$ maps $f^{-1}(X)\cap I$ onto $f^{-1}(Y)\cap I$.
\end{proof}

\section{The generic choice}
\begin{lemma}\label{generic}
The functions $u_k$ can be chosen so that, for every finite set $E$ of edges, the edges in $E$ have together at least $|E|$ ends outside $D$.
\end{lemma}
\begin{proof}
Let $U$ be the set of all families $u=(u_k)_k$ that satisfy \eqref{disp}, with the topology of pointwise convergence. By \eqref{disp}, $|u_k(x)|\le\frac12|x-c_k|$. So $U$ is a closed subset of a product of compact intervals. It is a compact Hausdorff space, and Baire's theorem holds in it.

\smallskip\noindent\emph{The bad sets.} Let $P=\Q\cup D$, which is countable. Consider a finite set $V$ of vertices, a finite set $F$ of arrows, each arrow $e$ with a tail $t(e)\in V$, a head $h(e)\in V$ and a label $l(e)$, and for each vertex $i$ an interval $J_i=[p_i,q_i]$ with $p_i\le q_i$ in $P$. Suppose that
\begin{enumerate}
\item[(i)] the intervals $J_i$ are pairwise disjoint;
\item[(ii)] $J_{t(e)}\subset(c_k,c'_k)$ for every arrow $e$ with label $k$;
\item[(iii)] different arrows with the same label have different tails;
\item[(iv)] the number $r$ of vertices $i$ with $p_i<q_i$ is less than $|F|$.
\end{enumerate}
Let $B\subset U$ be the set of all $u$ for which there are points $\varphi_i\in J_i$ with
\begin{equation}\label{place}
\varphi_{h(e)}=\varphi_{t(e)}+u_{l(e)}(\varphi_{t(e)})\qquad\text{for all }e\in F .
\end{equation}
Up to renaming vertices and arrows there are only countably many such configurations.

\smallskip\noindent\emph{$B$ is closed.} The map $(u,x)\mapsto u_k(x)$ is continuous on $U\times\R$, because $|v_k(y)-u_k(x)|\le\frac12|y-x|+|v_k(x)-u_k(x)|$. So \eqref{place} defines a closed subset of $U\times\prod_iJ_i$. Since $\prod_iJ_i$ is compact, the projection of this set to $U$, which is $B$, is closed.

\smallskip\noindent\emph{$B$ has empty interior.} For each $e\in F$ choose a Lipschitz function $b_e\colon\R\to\R$, with some constant $M_e$, that equals $1$ on $J_{t(e)}$ and vanishes outside $(c_{l(e)},c'_{l(e)})$ and on all other intervals $J_i$. This is possible by (i) and (ii). Let $u\in U$. For $0<\varepsilon\le1$ and $s\in\R^F$ put
\[w_k=(1-\varepsilon)u_k+\sum_{e:\,l(e)=k}s_eb_e .\]
If $\sum_e|s_e|M_e\le\varepsilon/2$, then $w_k$ has Lipschitz constant at most $\frac{1-\varepsilon}2+\frac\varepsilon2=\frac12$, so $w=(w_k)_k\in U$. If $\varphi_i\in J_i$ for all $i$, then (iii) gives $w_{l(e)}(\varphi_{t(e)})=(1-\varepsilon)u_{l(e)}(\varphi_{t(e)})+s_e$ for each $e$. So $w\in B$ implies that $s$ is in the image of $\prod_iJ_i$ under the map
\[\varphi\longmapsto\bigl(\varphi_{h(e)}-\varphi_{t(e)}-(1-\varepsilon)u_{l(e)}(\varphi_{t(e)})\bigr)_{e\in F}\in\R^F .\]
This map is Lipschitz, and $\prod_iJ_i$ is a box of dimension $r<|F|$. So the image has measure zero in $\R^F$. Hence for every $\varepsilon$ there are arbitrarily small $s$ with $w\notin B$. As $\varepsilon\to0$ and $s\to0$, $w$ converges to $u$ pointwise. So $u$ is in the closure of $U\setminus B$.

\smallskip\noindent\emph{Conclusion.} By Baire's theorem there is a $u\in U$ that lies in none of the sets $B$. Suppose that some finite set $E$ of edges has fewer than $|E|$ ends outside $D$, for this $u$. Let $V\subset\R$ be the set of all ends of edges in $E$. For $v\in V\cap D$ put $J_v=\{v\}$. For $v\in V\setminus D$ let $J_v$ be an interval with rational endpoints and with $v$ in its interior. If these intervals are short enough, (i) and (ii) hold, where the arrow of an edge $(k,x)$ goes from $x$ to $g_k(x)$ and has label $k$. Condition (iii) is clear and (iv) is the assumption on $E$. The points $\varphi_v=v$ satisfy \eqref{place}. So $u$ lies in one of the sets $B$, a contradiction.
\end{proof}

\section{The colouring}
From now on fix functions $u_k$ as in Lemma \ref{generic}. By Hall's theorem, in its version for infinite families of finite sets, we can assign to every edge $e$ one of its ends $m(e)\notin D$ so that different edges get different ends. We say that $e$ \emph{belongs} to the point $m(e)$. So every point outside $D$ has at most one edge that belongs to it, and points of $D$ have none.

If the edge $e$ belongs to $v$, let $p(v)$ be the other end of $e$, with $p(v)=v$ if the two ends coincide. The condition (b) of Lemma \ref{enough} for $e$ has the form
\begin{equation}\label{cond}
f(v)=a_v\iff f(p(v))=b_v ,
\end{equation}
where $a_v,b_v$ are two colours that depend on $e$: they are $X_k$ and $Y_k$ in one order or the other. Let $S$ be the set of points to which an edge belongs.

\begin{lemma}\label{finite}
Let $S_0\subset S$ be finite and let $f_0\colon\R\to K$. There is an $f\colon\R\to K$ that agrees with $f_0$ outside $S_0$ and satisfies \eqref{cond} for all $v\in S_0$.
\end{lemma}
\begin{proof}
Put $f=f_0$ outside $S_0$. Starting from a point of $S_0$ and applying $p$ repeatedly, we either leave $S_0$ or end up in a cycle inside $S_0$. Different cycles are disjoint.

\smallskip\noindent\emph{Cycles.} Let $v_1,\dots,v_m\in S_0$ be distinct, with $m\ge1$, $p(v_i)=v_{i+1}$ for $i<m$, and $p(v_m)=v_1$. Write $a_i,b_i$ for $a_{v_i},b_{v_i}$. Since there are at least three colours, there is a colour $\gamma$ with $\gamma\ne a_1$ and $\gamma\ne b_m$. Put $f(v_1)=\gamma$. Let $R_i$, for $2\le i\le m+1$, be the set of colours that can be reached at the $i$-th step, that is, the possible values of $\gamma_i$ in sequences $\gamma=\gamma_1,\gamma_2,\dots,\gamma_i$ with $\gamma_j=a_j\iff\gamma_{j+1}=b_j$ for $1\le j<i$. We claim that $R_i$ contains every colour other than $b_{i-1}$. For $i=2$ this holds because $\gamma\ne a_1$. If it holds for some $i\le m$, then $R_i$ contains at least two colours, so it contains one other than $a_i$. From that one, every colour other than $b_i$ can be reached. This proves the claim. For $i=m+1$ it gives $\gamma\in R_{m+1}$, so the values $f(v_2),\dots,f(v_m)$ can be chosen so that \eqref{cond} holds around the whole cycle.

\smallskip\noindent\emph{The other points.} Each remaining $v\in S_0$ reaches, by repeated application of $p$, a point where $f$ is already defined. Treat these points in the order of the number of steps needed. When it is the turn of $v$, the colour $f(p(v))$ is known. Put $f(v)=a_v$ if $f(p(v))=b_v$, and let $f(v)$ be any colour other than $a_v$ otherwise.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main}]
Give $K$ the discrete topology. The space $K^{\R}$ of all colourings is compact. For $v\in S$ the colourings that satisfy (a) of Lemma \ref{enough} and \eqref{cond} at $v$ form a closed set. Any finitely many of these sets have a common point: apply Lemma \ref{finite} to a colouring $f_0$ that satisfies (a), and recall that $S\cap D=\emptyset$. So all of them have a common point $f$. It satisfies (a) and (b), and Lemma \ref{enough} applies. The $n$ sets $f^{-1}(X)$ partition $\R$.
\end{proof}

\section{Remarks}
\begin{remark}\label{countable}
Theorem \ref{main} also holds for a countably infinite number of sets. Take $K=\{0,1,2,\dots\}$. Sections 2 and 3 apply without change. Instead of compactness, colour $\R$ directly. Points outside $S$ get arbitrary colours, subject to (a). Cycles of $p$ are coloured as in Lemma \ref{finite}. If neither of these is reached from a point $v$, then $v,p(v),p(p(v)),\dots$ are distinct. In each class of points whose sequences eventually merge, choose one such $v$, colour it arbitrarily, and colour the sequence step by step: given the colour of a point $w$, there is always a colour for $p(w)$ that satisfies \eqref{cond}. The remaining points are then coloured as at the end of the proof of Lemma \ref{finite}. This remark has not been checked in Lean.
\end{remark}
\begin{remark}
The third colour is needed twice: for the points $z_m$ in Lemma \ref{enough}, and to colour the cycles in Lemma \ref{finite}. With two colours the condition \eqref{cond} determines each colour from the other, and a cycle with an odd number of changes of colour cannot be coloured. By Ervin's theorem two colours cannot work, whatever the construction.
\end{remark}
\begin{remark}
The proof uses the axiom of choice to find the colouring. We do not know whether the sets can be Borel.
\end{remark}

\section{The Lean proof}
Theorem \ref{main} has been checked in Lean 4 with Mathlib. The proof has no gaps and uses only Lean's three standard axioms. The files are in the folder \texttt{lean} that accompanies this note. \texttt{Statement.lean} contains the statement. \texttt{Glue.lean} contains the gluing step of Lemma \ref{enough}, \texttt{Generic.lean} contains Lemma \ref{generic}, \texttt{Color.lean} contains Lemma \ref{finite} and the compactness argument, and \texttt{Main.lean} puts them together. The Lean proof of Lemma \ref{finite} differs from the one above: it is an induction that removes one point at a time.

\medskip\noindent\textbf{How this was made.} August Norman directed the project, chose to pursue open questions of this kind, and released this note. Anthropic's Claude (Opus 5.6) selected the question, found the proof, and wrote the text and the Lean files. Garrett Ervin, who posed the question, has told us that the Lean statement appears correct and that they know of no earlier solution.

\end{document}